\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm,url}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\author{Xiao Yichen\\[3pt]\small Independent Researcher\\\small ORCID 0009-0004-8474-7298}
\date{}
\ifdefined\pdfglyphtounicode
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenleftBig}{0028}
\pdfglyphtounicode{parenleftbigg}{0028}
\pdfglyphtounicode{parenleftBigg}{0028}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{parenrightBig}{0029}
\pdfglyphtounicode{parenrightbigg}{0029}
\pdfglyphtounicode{parenrightBigg}{0029}
\pdfglyphtounicode{bracketleftbig}{005B}
\pdfglyphtounicode{bracketleftBig}{005B}
\pdfglyphtounicode{bracketleftbigg}{005B}
\pdfglyphtounicode{bracketleftBigg}{005B}
\pdfglyphtounicode{bracketrightbig}{005D}
\pdfglyphtounicode{bracketrightBig}{005D}
\pdfglyphtounicode{bracketrightbigg}{005D}
\pdfglyphtounicode{bracketrightBigg}{005D}
\pdfglyphtounicode{floorleftbig}{230A}
\pdfglyphtounicode{floorleftBig}{230A}
\pdfglyphtounicode{floorleftbigg}{230A}
\pdfglyphtounicode{floorleftBigg}{230A}
\pdfglyphtounicode{floorrightbig}{230B}
\pdfglyphtounicode{floorrightBig}{230B}
\pdfglyphtounicode{floorrightbigg}{230B}
\pdfglyphtounicode{floorrightBigg}{230B}
\pdfglyphtounicode{ceilingleftbig}{2308}
\pdfglyphtounicode{ceilingleftBig}{2308}
\pdfglyphtounicode{ceilingleftbigg}{2308}
\pdfglyphtounicode{ceilingleftBigg}{2308}
\pdfglyphtounicode{ceilingrightbig}{2309}
\pdfglyphtounicode{ceilingrightBig}{2309}
\pdfglyphtounicode{ceilingrightbigg}{2309}
\pdfglyphtounicode{ceilingrightBigg}{2309}
\pdfglyphtounicode{braceleftbig}{007B}
\pdfglyphtounicode{braceleftBig}{007B}
\pdfglyphtounicode{braceleftbigg}{007B}
\pdfglyphtounicode{braceleftBigg}{007B}
\pdfglyphtounicode{bracerightbig}{007D}
\pdfglyphtounicode{bracerightBig}{007D}
\pdfglyphtounicode{bracerightbigg}{007D}
\pdfglyphtounicode{bracerightBigg}{007D}
\pdfglyphtounicode{angbracketleftbig}{27E8}
\pdfglyphtounicode{angbracketleftBig}{27E8}
\pdfglyphtounicode{angbracketleftbigg}{27E8}
\pdfglyphtounicode{angbracketleftBigg}{27E8}
\pdfglyphtounicode{angbracketrightbig}{27E9}
\pdfglyphtounicode{angbracketrightBig}{27E9}
\pdfglyphtounicode{angbracketrightbigg}{27E9}
\pdfglyphtounicode{angbracketrightBigg}{27E9}
\fi
\title{Listing Latin subsquares of prescribed order just below half the order}
\begin{document}
\maketitle
\begin{abstract}
Let $n=2m+s$ with $m,s$ positive. Given the complete table of a Latin square of order $n$, we list all subsquares of order $m$. For fixed $0<\epsilon<1/12$ and $s\le n^{1/12-\epsilon}$, the deterministic time and space bounds are $O_\epsilon(n^2)$ on a word RAM. The method uses approximate binary equations, dimension reduction and simultaneous character sums. For fixed $s$, explicit lists of labels give a matching worst-case lower bound along an infinite sequence of orders. A second algorithm uses closure and edge-disjoint paths. It takes $O(sn^3)$ time under a stated quadratic lower bound on $n$ in terms of $s$. Neither algorithm is given an initial subsquare.\par\smallskip\noindent\textit{Keywords.} Latin square, subsquare, listing algorithm, character sum, edge-disjoint paths.
\end{abstract}
\section{The problem and the bounds}
Write $R,C,S$ for the three label sets of a Latin square $L$. They have the same size $n$. Any two labels from different sets determine exactly one cell $(i,j,L(i,j))$. A subsquare of order $m$ consists of sets $I\subseteq R$, $J\subseteq C$, $K\subseteq S$, each of size $m$, such that $L(I,J)\subseteq K$. The table on $I\times J$ uses every symbol of $K$ once on each of its rows and columns. We may therefore permute the roles of the three axes.

Throughout, $n=2m+s$ with $m,s\ge 1$. A proper subsquare can have order at most $n/2$. We study prescribed orders approaching this boundary from below. In particular $n$ may be even. The input gives no distinguished sets or cell markings. Our output lists the three sets of each solution, in increasing order on their respective axes. We use a word RAM with words of $\Theta(\log n)$ bits, large enough to address the input. We count constant-size integer and bit operations on words at unit cost. Larger vectors are charged explicitly.

\begin{theorem}\label{thm:main}
For fixed $0<\epsilon<1/12$ the list can be computed deterministically in $O_\epsilon(n^2)$ time and space if $1\le s\le n^{1/12-\epsilon}$. For each fixed $s$ this order of time is best possible in the worst case when each reported label takes one word.
\end{theorem}
The lower bound is attained along a sequence of orders for each fixed defect. It makes no assertion for every admissible order or for compressed output.

\begin{theorem}\label{thm:path}
There is a deterministic search taking $O(sn^3)$ time and $O(n^2)$ space whenever
\[
                   n\ge 1+6s\max\{s+1,3s-2\}.
\]
The search has a finite fallback below this threshold.
\end{theorem}

The two bounds address different ranges. For example the explicit condition in Theorem~\ref{thm:path} holds for $s=4$ and $n=508$. Our proof of Theorem~\ref{thm:main} has a much larger threshold. We give the search first, then the compression and reconstruction arguments.

Browning, Vojt\v{e}chovsk\'y and Wanless \cite[Theorem 2]{BVW} characterize possible orders of two overlapping subsquares. We use the necessity of their inequalities to control output size. The closure process and the doubling of nested subsquares also arise in canonical labelling, see Gill, Mammoliti and Wanless \cite[Procedure 2 and Lemma 2]{GMW}. Their aim is canonical labelling, with an average-case running time. Here the list and time bounds apply to each input in the stated ranges. In the search we apply the successive-forest construction used in sparse connectivity certificates, see \cite[Section 3.3, Lemma 3.3.4]{K}. We give all the arguments needed for the algorithms below.
\section{Incidence restrictions and the length of the list}
Call the labels of a solution inside and all others outside. On a line of an inside label the other two labels have equal status. For example, every row in $I$ maps $J$ bijectively to $K$ and its complement to the complement of $K$. On a line of an outside label no cell has two inside labels. There are $m$ inside labels on each other axis and their appearances on this line are disjoint. Consequently exactly $s$ cells on the line have three outside labels. Call them exceptions. All other cells on that line have one inside label.

\begin{lemma}\label{lem:count}
If $n>4s^2+3s$, there are at most $n$ solutions.
\end{lemma}
\begin{proof}
Two distinct solutions have a common cell. Indeed, if two axes have common labels the third does too. Otherwise we may take their column sets and their symbol sets to be disjoint. A row belonging to just the first solution has only $s$ possible symbols on the $m$ columns of the second. On these columns the first solution's symbols are excluded because the row has already used them on the first column set. The second solution's symbols are excluded because the row lies outside the second solution. If their row sets coincide, a column outside both column sets has only $s$ possible symbols on the common rows. Both are impossible.

The three intersection sizes coincide, by the bijection on a common line. Write $u$ for their value and $d=m-2u$. The common cells form a proper subsquare of each solution, so $d\ge0$. On a row of the first solution outside the second, the $m-u$ columns of the second outside the first have only $u+s$ possible symbols. Thus $d\le s$. For the sharper restriction, the two rectangles on row and column labels belonging to opposite solutions only contain $2(m-u)^2$ cells altogether. Their symbols lie outside both symbol sets. Within the union of the two row sets and the union of the two column sets every symbol occurs at least $2(2m-u)-n$ times. An outside symbol can occur there only in these two rectangles. This is the counting step of \cite[Theorem 2]{BVW}. It gives
\[
 0\le 2(m-u)^2-(2(2m-u)-n)(u+s)
     =(2d-s)u+d^2+(s-d)^2.
\]
Since $u\ge(n-3s)/4>s^2$, integrality forces $2d\ge s$.

Use a vector with entries $+1$ on the inside rows and $-1$ elsewhere. Every vector has sum $-s$. Any two distinct vectors have scalar product $n-4(m-u)=s-2d\le0$. They are linearly independent over the reals. In a nontrivial dependence the coefficients sum to zero. Equating the positive and negative parts gives two nonempty positive combinations representing the same vector. Their scalar product is nonpositive, although the common vector has strictly negative coordinate sum. This is impossible.
\end{proof}

For a lower bound let $V$ be the nonzero vectors in $\mathbb F_2^b$, $b\ge2$. Put $x\circ x=x$ and $x\circ y=x+y$ when $x\ne y$. This is a Latin square since in row $x$ the off-diagonal entries run through $V\setminus\{x\}$. Take its direct product with any square of order $s$. This gives
\[
       n=s(2^b-1),\qquad m=s(2^{b-1}-1).
\]
The nonzero part of each binary hyperplane, times the entire second factor, gives one solution. The $2^b-1$ distinct hyperplanes yield at least $n/s$ solutions. Along these orders writing $3m$ labels per solution requires $\Omega_s(n^2)$ time. This lower bound says nothing about a compressed answer or a decision procedure.
\section{A search with a fixed outside symbol}
Starting with inside labels on at least two axes, repeatedly complete a pair of known inside labels to a triple. If the closure fits a solution, the three sets obtained are equally large. This follows directly from closure under the forward and inverse maps on a known line. In fact the closure itself is a subsquare. Write $t$ for its order. Adding any inside label outside it at least doubles $t$ upon closing again. The added label and the $t$ old labels on a second axis give $t$ distinct labels outside the old set on the third. Thus a branch stops if $t>m$, if $m/2<t<m$, or if a specified outside label has entered the closure. At $t=m$ the closure is a solution provided that it respects the specified labels. It takes $O(n^2)$ operations to find a closure, by processing a pair just when its later endpoint enters. The three lookup tables, including inverse maps, take $O(n^2)$ space. For each closure the extra lists of labels, flags and pending insertions take $O(n)$ space.

Suppose an outside symbol $z$ is given. A group of edges of its row--column matching will be provisionally treated as free of exceptions. We will arrange that some group tried for each actual solution has this property. For now assume the group size is at least $6s$. When $t<3s$, at most $2t$ of these edges touch a row or column in the closure. Take any remaining edge. Branch by adding one endpoint or the other as inside and close again. At least one choice preserves the solution whenever the provisional assumption holds.

For larger $t$ we can select an edge without a provisional assumption.

\begin{lemma}\label{lem:forest}
Let $3s\le t\le m/2$. Given a closed subsquare of order $t$ and an outside symbol $z$ not in the closure, one can find a $z$-edge disjoint from the inside rows and columns already known, with exactly one endpoint inside in every solution extending the data.
\end{lemma}
\begin{proof}
Form the bipartite union of the $t$ matchings of the symbols in the closure. Inside status is constant on each connected component. Each side of a component has the same size, at least $t$. One component is the complete bipartite graph on the rows and columns in the closure. No $z$-edge joins these two sets. Discard the $2t$ edges meeting either set.

On each remaining component contract its rows to one vertex and its columns to another. Retain the remaining $z$-edges, including multiplicities, between these left and right vertices. The resulting bipartite multigraph has $v\le 2(n-t)/t$ vertices and
\[
          n-2t\ \ge\ 2(n-t)/3\ \ge\ sv
\]
edges, since $4t\le n$. Insert each edge into the first of $s$ forests where it creates no cycle. The forests together hold at most $s(v-1)$ edges. Some edge is refused by all of them. Its endpoints are linked by a path in each forest, and these paths are edge-disjoint. Including the edge itself gives $s+1$ edge-disjoint paths of odd length.

In any solution at most $s$ such edges are exceptions. On at least one path all edges join vertices of opposite status. The two endpoints have opposite status, as required. The path witnessing this may depend on the solution.
\end{proof}

Branch at the edge supplied by the lemma in the same way as for the small closure. Each surviving child has order at least twice that of its parent. Starting at order $t_0$ the entire binary search visits $O(m/t_0)$ nodes, counting failed children. The components take $O(nt)$ time by traversal. Union by size suffices for each forest and costs $O(sn\log n)$ altogether at a node. Under the numerical hypothesis of Theorem~\ref{thm:path} this is $O(n^2)$.
\section{Choosing the first labels}
First suppose we know a single inside symbol. We maintain a nonempty set $A$ of symbols assumed inside, starting with this one. Consider the components of the union of their matchings. Each component has equally many rows and columns. Call this number its mass, and let $c$ be the number of components. If $c=1$, or a mass exceeds $n-m$, the assumptions are inconsistent. We can stop also if $|A|>m$.

Take one representative row per component. There is a symbol $z$ sending at least $c-1$ representatives outside their components. Indeed, over all $n$ symbols each representative stays in its own component a number of times equal to its mass, for a total of $n$ stays. Since $c\ge2$, such a $z$ is outside $A$. Consider both possibilities for $z$.

\paragraph{Inside.} Add $z$ to $A$. The new number of components is at most $(c+1)/2$. At least $c-1$ of the components are involved in mergers, and every nonsingleton merger joins at least two. Along the unique chain of inside continuations the sum of the values of $c$ is $O(n)$.

\paragraph{Outside.} More than half the $z$-edges have both endpoints in components of mass at least $n/(4c)$. The smaller components contain fewer than $n/4$ labels on each side. Divide the edges into $s+1$ groups with sizes differing by at most one, starting each with such a large-mass edge. The hypothesis ensures that the choice is possible and that each group has size at least $6s$. At least one group has no exception. Try each group as the provisional group of the preceding section, branching on the two endpoints of its first edge. Closing an endpoint together with $A$ includes its entire component. Thus the starting order is at least $n/(4c)$.

This gives $O(sc)$ search nodes in the outside case. Summing over the inside chain gives $O(sn)$ nodes in all. Recomputing the components and finding $z$ by scanning the table at each step of the chain costs at most $O(n^3)$.

\paragraph{No inside label supplied.}
For $s=1$, choose two cells of one row. Either that row is inside or at least one of the two columns or two symbols is inside. Try all five choices. For $s\ge2$, take a single fixed cell. If any label of this cell is inside, we have just described how to proceed, at a cost of at most three initial searches.

In the remaining case all three labels of the fixed cell are outside. For each of the three lines through this cell, remove the common cell and divide its remaining $n-1$ cells as evenly as possible into $g=3(s-1)+1$ groups. Use the same group indices on the three lines. Each group has size at least $6s$. Since each line has only $s-1$ exceptions left, there is a single index giving clean groups on all three lines. Try every index. On the fixed row use the first cell of the chosen group to branch on an inside label of another axis. The fixed label on that axis is outside. Use it as the outside symbol, interchanging axes as needed. Use the first edge of its group of the same index to branch on a second inside label of another axis. We can now close, then continue with this last provisional group. The $4g$ starting choices contribute $O(sn)$ nodes.

\begin{proof}[Proof of Theorem~\ref{thm:path}]
For every solution there is a correct initial choice. If we start with inside symbols, the component count decreases until the solution takes an outside branch. The compatible inside chain cannot end at one component. A clean group exists in every required choice. Lemma~\ref{lem:forest} allows binary branching even after this group is no longer large enough. Thus the path for each solution reaches a terminal closure of order $m$. Conversely each such output is a subsquare. A binary trie on the three indicator vectors suppresses duplicates in $O(n)$ time per encounter. By Lemma~\ref{lem:count} it takes $O(n^2)$ space under the stated bound. The $O(sn)$ nodes each take $O(n^2)$ time. In depth-first order one may release the component graphs and forests before descent, keeping only the closures and choices along a branch of logarithmic depth. This proves both bounds.
\end{proof}

Below the threshold in Theorem~\ref{thm:path}, use the exhaustive column-set procedure at the end of the proof of Theorem~\ref{thm:main}. This fallback uses no binary trie.

For the branching search itself, the following observations concern only termination and completeness below the threshold. Start with one row and $s+1$ of its cells if the three-line grouping is impossible. If the starting large-mass edges run out, fill the remaining groups with arbitrary edges. If no unused group edge is available and the forest test does not find a forced pair, choose $s+1$ of the $n-2t$ outside-symbol edges avoiding the closure. Try both endpoints of each. Since $t\le m/2$ there are enough edges, and one has exactly one inside endpoint. Termination and completeness persist, though the node bound need not.
\section{Binary representations and simultaneous selection}
We turn to Theorem~\ref{thm:main}. Write $a_i,b_j,c_k\in\mathbb F_2$ for the bits indicating outside status. Let $e_{ij}$ indicate an exception. The cell equation is
\[
             a_i+b_j+c_{L(i,j)}=e_{ij}.
\]
The left side is odd precisely at the exceptions because exactly one outside label is forbidden. Each line on any axis has at most $s$ exceptions. Our initial objective is to enclose all valid triples of bit strings in a small linear space. We do not assume that the solutions themselves are closed under addition.

\begin{lemma}\label{lem:select}
Given a stream of linear forms in $D$ binary variables, one can select a form from the first
\[
               M(D,E)=(D+1)(E+1)+1
\]
terms with the following property simultaneously for all parameter values $y$ and bits $v$. If at most $E$ forms evaluated at $y$ differ from $v$, the selected form evaluates to $v$. Each insertion costs $O((D+1)^2\log(E+2))$ elementary operations.
\end{lemma}
\begin{proof}
Append a final one to each coefficient vector. Maintain $E+1$ initially empty independent lists. Insert a vector in the first list in whose span it does not lie. At the first vector lying in all the spans return its original form. At most $(D+1)(E+1)$ insertions can succeed. For a pair $(y,v)$ as in the statement some list contains no vector having scalar product one with $(y,v)$. The returned vector lies in its span. Each input position was used at most once, even if the stream contains repeated forms. The spans are nested in decreasing order. Binary search and incremental elimination give the cost bound.
\end{proof}

We will also use a homogeneous version. Do not append a one, and process the entire stream, recording each vector already in every span as a homogeneous equation. Every parameter with at most $E$ nonzero evaluations satisfies the recorded equations. After restricting parameters to their common null space at most $(E+1)D$ positions can have a nonzero coefficient vector, since only the inserted positions may do so. The exceptional positions in this assertion work for all remaining parameters together. An independent basis of the equations suffices.
\section{Compressing a candidate space using representative lines}
\begin{lemma}\label{lem:compress}
Let $U\le\mathbb F_2^{3n}$ have dimension $d$ and contain all solutions. Set $B=(s+1)d$ and $\eta=2dB/n$. If $\eta<1$, a subspace $U'$ containing all solutions and satisfying
\[
                         |U'|\le \frac{4n}{1-\eta}
\]
can be constructed in $O(n(d+1)^3\log(s+2))$ operations. The input includes the inverse tables.
\end{lemma}
\begin{proof}
We may assume $d>0$. Choose a basis of $U$. Write $A_i,B_j,C_k$ for the coefficient vectors of the individual coordinates on its parameters, using subscripts to distinguish column vectors from the bound $B$. For each axis choose at most $d+1$ actual labels whose coefficient vectors affinely span those on that axis. This can be done by selecting a base point and a basis of the differences.

For every selected line process the $n$ residual vectors
\[
                       A_i+B_j+C_{L(i,j)}
\]
using the homogeneous procedure with budget $s$. Use fresh lists on each line and the original coefficients throughout. Restrict $U$ to the common kernel of all recorded equations. The resulting $U'$ retains every solution. On each selected line at most $B$ residual vectors remain nonzero. Let the same letters denote the restricted coefficients. The selected labels may lose independence but retain their affine spanning property.

Let $H$ be generated by differences of row vectors and differences of column vectors. A basis may be chosen from the differences between a selected vector and the base point on its own axis. Put mass $1/n$ at each $C_k$, with multiplicity, to form a probability measure $\mu$. For a selected row $i$, match $C_{L(i,j)}$ with $A_i+B_j$ as $j$ varies. These entries disagree at most $B$ times. Thus $\mu$ is within total variation $B/n$ of the distribution of $A_i+B_j$ with uniform $j$. For the difference of two selected rows, translating $\mu$ by that difference changes it by at most $2B/n$ in total variation. The same argument works for selected columns. By the triangle inequality and translation invariance each translation by an element of $H$ costs at most $2dB/n$. The average $\bar\mu$ of the translates over $H$ therefore has total variation distance at most $\eta$ from $\mu$.

Every point mass of $\bar\mu$ is at most $1/|H|$ since $\bar\mu$ is constant on cosets of $H$. The support of $\mu$ has at most $n$ elements, so
\[
         1-\eta\le\bar\mu(\operatorname{supp}\mu)\le n/|H|.
\]
Each selected symbol line has a zero residual since $B<n$. All selected symbol vectors belong to $A_0+B_0+H$, where the subscripts denote the two base points. The affine spanning property implies the same for all symbols. Hence all coordinate vectors lie in the sum of $H$ and the span of $A_0,B_0$. Together they span the dual parameter space of $U'$. This proves $|U'|\le4|H|$ and the claim.

There are at most $3(d+1)$ selected lines. Selecting representatives, maintaining a basis of the recorded equations, computing the kernel and rewriting the coordinates take at most the claimed cost, using elementary elimination. The line lists can be reused after each line.
\end{proof}
\section{Starting several exact trees}
We now construct the space to which Lemma~\ref{lem:compress} will be applied. In the remainder of the asymptotic argument $1\le s\le n^{1/12-\epsilon}$ and $n$ is sufficiently large in terms of $\epsilon$. Set
\[
 N=\lceil\log_2 n\rceil,\qquad
 r=\lceil\log_2(s^5 N^{12})\rceil,\qquad
 L_0=2^r,\qquad t=s(r+1)+1 .
\]
Here $t$ counts trees. In particular $t=O(sN)$ and
\[
                     (tL_0)^2=O(s^{12}N^{26})=o(n).
\]
Relabel symbols using row zero. Let $\pi_i$ send a column $j$ to the column of row zero containing $L(i,j)$. Each $\pi_i$ is a permutation and, for each $j$, the values $\pi_i(j)$ run through all columns. The cell equations give
\begin{equation}\label{eq:prop}
 b_{\pi_i(j)}=b_j+a_i+a_0+e_{ij}+e_{0,\pi_i(j)} .
\end{equation}
For fixed $i$ at most $s$ first error terms occur. When each new target is assigned just once, the second error term affects at most $s$ assignments over any collection of such steps with distinct targets.

Start with $t$ distinct columns, one root for each tree. At each of $r$ steps let $W$ be the union of the current trees. Choose $i$ with $W\cap\pi_i(W)=\varnothing$. This is possible since the sum of the intersection sizes over all rows equals $|W|^2<n$. Append every image to the tree of its preimage, with that preimage as parent. This keeps the trees disjoint and doubles each size. The total search cost is $O(ntL_0)$.

Attach to each root a variable representing its column bit. In each tree introduce a variable for $a_0$ and one for each chosen relative row bit $a_i+a_0$. We use separate parameter spaces for different trees. At a child store the sum of the parent's form and the relative bit of the chosen row. For any one solution, mark the trees in which some edge saw either error term in \eqref{eq:prop}. At most $rs+s$ trees are marked. At least one tree is therefore exact for this solution under its true parameter assignment. It contains $L_0$ exact column labels. We do not need to identify it. In the next steps every assertion concerning a true joint assignment in one tree refers to a solution for which this initial tree is exact.
\section{Propagation and exact recovery of the coordinates}
Process each tree separately. The problem is to extend its estimated column bits far enough for simultaneous correction while spending only $O(n^2/t)$ table operations per tree. We first grow a set and then translate a fixed set. Each time a row is chosen we introduce one new variable for its relative bit. The same relative bit may receive several variables, which can only enlarge our candidate space. Forms already assigned are never overwritten.

\paragraph{Growing set.} Starting from the $L_0$ columns of the tree, perform
\[
               k=\left\lceil\log_2\frac{2n}{tL_0}\right\rceil
\]
steps. At each step replace the present set $V$ by $V\cup\pi_i(V)$, maximizing its size. If $v=|V|$, on average the next complement has size $(n-v)^2/n$. Thus the final set $F$ satisfies
\[
 n(1-\exp(-2^kL_0/n))\le |F|\le 2^k L_0,
 \qquad n/t\le |F|\le4n/t .
\]
The lower estimate uses $1-\exp(-2/t)\ge 1/t$ for $t\ge2$. Scanning all rows at each step costs $O(n\sum_{a<k}2^aL_0)=O(n^2/t)$. For each newly covered column use its preimage and the new variable in \eqref{eq:prop}, discarding the error terms. A previous error gives at most one additional error per step, and at most $2s$ fresh errors occur. The final error count is at most
\[
                          h=2s(2^k-1).
\]

\paragraph{Fixed set.} Start with $F$ covered and continue until at most $n/t$ columns remain uncovered. At each step choose a translate $\pi_i(F)$ covering as many new columns as possible. If $w$ columns are uncovered, the average gain is $w|F|/n\ge w/t$. We need $j=O(t\log t)$ steps. For each new target use its preimage in the original $F$, not an estimate added later. This gives the bounds
\[
 \begin{aligned}
 D&=2+r+k+j=O(sN^2),\\
 H&=h+j(h+2s)=O\bigl(sn(1+\log t)/L_0\bigr)
 \end{aligned}
\]
on the parameter dimension and the total number of incorrect estimates. For the second estimate use $h+2s=2s\,2^k$.

For each target column store the indices of all translates of $F$ containing it. There are $n|F|$ incidences. Maintain the gains of all translates. On covering a new target lower the gains on its incidence list. Each incidence is used at most once in these updates. Scanning all gains to choose a maximizer costs $O(nj)$ in total. Together this costs $O(n^2/t)$ as $t^2\log t=o(n)$. All comparisons use only table indices, counts and membership bits. Assigning forms by copying their bits costs an additional $O(nD)$, once per new column.

\paragraph{Correcting the rows.}
For each row $i$ form the stream
\[
             \widehat b_j+\widehat b_{\pi_i(j)}
\]
over covered $j$ with covered image. At most $2H+2s$ evaluations can differ from $a_i+a_0$. Use Lemma~\ref{lem:select} on the first
\[
 M=M(D,2H+2s)=O(s^2 nN^3/L_0+s^2N^2)
\]
terms. There are enough, since $M=o(n)$ and at least $n-2n/t$ terms are available. Reading the covered list takes at most $M+n/t$ positions per row. We have recovered a form for the relative row bit. Adding the variable for $a_0$ yields a form for $a_i$.

\paragraph{Correcting the symbols and columns.}
For a fixed symbol $v$, use the $L_0$ exact initial columns. For each such column $j$ look up the row $i$ with $L(i,j)=v$. The forms for $a_i+b_j$ give at most $s$ outliers. We need only $M(D,s)=o(L_0)$ terms to select a correct form for $c_v$. Finally on each column use the exact row and symbol forms and the same budget $s$ to obtain its form. These steps work simultaneously for all solutions having this clean initial tree.

Each tree yields a linear image in $\mathbb F_2^{3n}$ by reading the $3n$ forms. Take the sum $U$ of all these images. Every solution lies in some image, hence in $U$. We have
\[
                    d=\dim U\le tD=O(s^2N^3).
\]
We have used sums of subspaces only to guarantee containment. In particular an arbitrary vector in the sum need not represent a subsquare.
\section{Testing all parameters in one pass}
Apply Lemma~\ref{lem:compress} to obtain $U'$. Write $D'=\dim U'$. Use the restricted coefficients on a basis of $U'$. For $x,y\in\mathbb F_2^{D'}$ put
\[
     [x]_y=x\cdot y\ \text{as a bit in }\{0,1\},
     \qquad \chi_y(x)=(-1)^{[x]_y}.
\]
For each of the three axes make a histogram of its coefficients. Its Walsh transform at $y$ is the sum of $\chi_y$ over those labels, counted with multiplicity. Exactly $m$ labels on the axis are inside if and only if this sum equals $-s$.

For each cell let $x,z,w$ be its row, column and symbol coefficients, and put $u=x+z+w$. The nonnegative integer
\[
                [u]_y[x+z]_y+[u]_y[x+w]_y
\]
is positive precisely when exactly one label is outside. Indeed, $u$ must evaluate to one, and the case of three outside labels makes both other factors zero. To add four times this test to a joint total for all cells, store a fourth, signed histogram. For each of the two choices $v=x+z,x+w$ add the formal sum
\[
                \delta_0-\delta_u-\delta_v+\delta_{u+v}.
\]
Its transform is $(1-\chi_y(u))(1-\chi_y(v))=4[u]_y[v]_y$. Thus a zero in the last transform is equivalent to the absence of any forbidden cell. Together with the three size tests this is necessary and sufficient. Enumerate the surviving points $y$ and read out their inside sets. Because the parameter basis is independent, distinct points give distinct triples of sets.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The inverse lookups and the table scans for the trees take $O(n^2)$ time. The additional elementary work for constructing and selecting forms in all trees is bounded by
\[
 \begin{aligned}
 O(tnMD^2N+tnD)
 &=O(n^2s^5 N^9/L_0 + ns^5 N^8+tnD)\\
 &=o(n^2).
 \end{aligned}
\]
The factor $N$ covers binary searches in the lists of bases. Summing the images by elimination on their $3n$ coordinates costs $O(n(tD)^2)$. Since $d=O(s^2N^3)$,
\[
 (s+1)d^2/n=o(1),\qquad n(d+1)^3\log(s+2)=o(n^2).
\]
Consequently the compression applies and $2^{D'}=O(n)$. A reduced coefficient now fits in a constant number of words. Use direct addressing to form the four histograms in $O(n^2)$ time. For completeness, the transform replaces the two halves of an array by their pointwise sum and difference, then recursively transforms each half. Splitting the character by its highest coordinate proves correctness and gives $O(D'2^{D'})$ operations per histogram. All intermediate integer magnitudes are $O(n^2)$ by the sum of absolute histogram contributions. The parities for decoding can be tabulated for all $D'$-bit strings by removing the last bit. Reading out the lists then takes $O(n^2)$ time. All tables, lists of coefficients and elimination storage fit in $O(n^2)$ words. The output lower bound was proved after Lemma~\ref{lem:count}.

For each fixed $\epsilon$ only finitely many input orders in the range of the theorem can fail the asymptotic conditions. We can explicitly check disjointness, sample availability and the final dimension. A fallback at small orders is to take every $m$-set of columns and group the rows by the symbol set seen there. Each such group has size at most $m$, by the Latin property on any one of the chosen columns. A group of size $m$ is exactly a solution on those columns. This is a terminating procedure independent of the large-order analysis.
\end{proof}
\section{Finite checks and limitations}
The proofs use no computational enumeration. The examples below test the interpretation of the algorithms and the handling of failures. We give enough information to distinguish a check of the entire list from a test of one constituent step.

\paragraph{Search.}
We compared the complete triples of sets against exhaustive grouping by column sets on 235 inputs of orders three through twelve, counting relabellings and repetitions. The families included cyclic tables, direct products from Section~2 and tables containing a prescribed subsquare. The comparisons covered 4355 output triples, counted separately per input. An initial version of the starting rule missed a solution even in order three. It took the two columns and two symbols at two cells of a row, forgetting the possibility that the row itself was inside. The five choices in Section~4 correct this error.

For larger cases we tested the product family of Section~2, using a cyclic square for the second factor. The output was compared to the list of all the binary hyperplane constructions, without assuming in advance that there could be no others. Here are six of the tests. The last column counts occasions on which the forest argument provided a pair for branching. These counts concern one fixed choice of representatives and input order.
\[
\begin{array}{rrrrr}
 n&s&m&\text{solutions}&\text{forced pairs}\\ \hline
 62&2&30&31&98\\
 126&2&62&63&187\\
 189&3&93&63&186\\
 254&2&126&127&356\\
 381&3&189&127&422\\
 508&4&252&127&676
\end{array}
\]
All six used the same search, with no small-instance fallback at a branch.

\paragraph{Linear method.}
We tested compression on deliberately enlarged spaces, adding three dense directions and two coordinate directions to the span of the known solutions. On the six tables above and one relabelling of each, the final filter returned exactly the expected sets. This tests compression given an enclosing space. Separately we attempted the entire reconstruction starting only with the six tables. For these small orders we chose smaller initial trees and varied the length of the growing phase. A tree was accepted only if all required forms were obtained by the selector. We did not take the union of a proper subcollection of successful trees. There were 22 parameter choices in all. Of these, 21 failed to yield enough forms. At order 254 with eleven trees of depth four and a growing phase ending at the first $k$ with $2^k t L_0\ge4n$, the linear method returned exactly the same 127 solutions as the search. The saved summary gives counts for each of the eleven trees. It does not record each choice of a linear form. Thus the asymptotic bound alone is a poor guide to the choice of method at these orders.

\paragraph{What is certified.}
The computational records cover finite checks only. A separate Lean development treats the odd-path implication given the edge-disjoint walks, and the weight of a single cell. It does not construct the walks or verify either full algorithm. Both local declarations passed compilation and independent kernel checks. These checks establish neither priority nor an experimental speedup.
\section*{Context and scope}
The overlap restrictions in \cite{BVW} and the subsquare and labelling procedures in \cite{GMW} provide structural background. Bonato, Jones, Marbach and Mishura \cite[Lemma 15]{BJMM} describe closure as propagation in a hypergraph when the initial lines belong to at least two of the three classes. The listing problem here requires all solutions of a prescribed order without an initial set of lines. The path argument uses the forest certificates described by Karger \cite[Section 3.3]{K}, who credits Lemma 3.3.4 to Nagamochi and Ibaraki \cite{NI}. The problem here specifies one target order and requires all three lists of labels for every answer. The output argument uses a sequence of input orders. It does not assert the same cost for compressed output or for a decision problem.
\section*{Coverage and review}
The input is a complete Latin square. The output consists of all subsquares of one given order strictly below half the input order. Complexity is measured on a word RAM. The lower bound concerns explicit lists. Finding transversals or determining which cell pairs extend to a transversal is outside this claim. The Lean source, programs and run records are private and are not distributed with this paper. Neither the asymptotic complexity nor the full implementation has been machine verified. Performance in the finite fallback regime should be evaluated separately.

\section*{Human and AI contributions}
Xiao Yichen set the research direction and objectives, organized the work, allocated computing resources, made interim research decisions, selected the result and managed dissemination.

OpenAI Codex contributed to the mathematical exploration and proof derivations, Lean formalization, implementation, computational checks, literature searches and preparation of the manuscript.

\end{document}